\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}
\newcommand{\EE}{\mathbb E}\newcommand{\ind}{\mathbf 1}
\title{Short three-term progressions of Chen primes}
\author{Hugejile Liang}\date{}
\begin{document}\maketitle
\begin{abstract}
Let $L=\log X$ and let $\mathcal B\subset(X,2X]$ consist of $\gg X/L^2$ integers $q$ for which $q(q+2)$ avoids primes up to a fixed positive power of $X$. We obtain conditional lower bounds of order $XH/L^6$ for three-term progressions in $\mathcal B$ with positive step at most $H$. For $H=CL^8$ we assume the earlier relative theorem of Shao with normalized displacement averages. For $H=L^{6+\epsilon}$ we assume the relative theorem and rank bounds of his later preprint. For each fixed $\rho>0$, all but at most $\rho X/L^2$ members support $\gg_\rho H/L^4$ progressions as centres, taking $C$ sufficiently large depending also on $\rho$ in the first case. We verify the tests for two divisor weights and apply the bounds to Chen primes.
\end{abstract}
{\small\noindent\textit{2010 Mathematics Subject Classification.} 11P32, 11N36.\par
\par
\noindent\textit{Short title.} Short progressions of Chen primes.\par}
\noindent Write $P^-(n)$ for the least prime divisor of $n>1$. A Chen prime here is a prime $q$ with $q+2$ prime or a product of two primes both exceeding $q^{3/11}$, following Green and Tao~\cite[Section 6]{GT}. They proved the existence of three-term progressions of Chen primes. Zhou~\cite{Zhou} proved existence for arbitrary progression length. Our question concerns the size of their positive common difference and the number of progressions at each centre. All logarithms are natural. The constants in lower bounds need not be effective.
\section{The eight-power window}
\begin{theorem}\label{thm:published}
Assume Theorem 1.4 of \cite{ShaoOld} with the normalized displacement average specified below. Fix $c,\delta>0$ and let $L=\log X$. Suppose $\mathcal B\subset(X,2X]\cap\mathbb Z$ has at least $\delta X/L^2$ elements and $P^-(q(q+2))>X^c$ for each member $q$. For $H=C L^8$, for each sufficiently large fixed $C$ in terms of $c,\delta$, there are $\gg_{c,\delta} XH/L^6$ pairs $(p,h)$ with $1\le h\le H$ and $p-h,p,p+h\in\mathcal B$. For fixed $\rho>0$, increasing $C$ in terms of $\rho$ as well, all but $\rho X/L^2$ members are centres of $\gg_{c,\delta,\rho} H/L^4$ such progressions.
\end{theorem}
The proof uses the earlier relative theorem of \cite{ShaoOld} with the following convention. In Definition 2.1(3) of arXiv:1509.04955 the displacement sum is interpreted as $|D|^{-1}\sum_{d\in D}$ for the nonempty displacement set $D$, as required by the empty subfamily. All uses of this theorem below assume this normalization. We develop the common divisor-weight estimates first. The next theorem alone requires the later relative input.
\section{Counting progressions in a two-point sieve}\label{sec:narrow}

Theorem~\ref{thm:narrow} uses the
relative counting theorem and the bounds on ranks of systems of forms
in Shao's November 2026 preprint~\cite{Shao}. We treat these as external
inputs. Shao's theorem for dense subsets of the primes alone would
not apply to a set of size $X/(\log X)^2$. We verify the hypotheses of
his relative theorem using two factors at each position. The divisor
calculation below follows the approach of~\cite{ShaoOld,Shao}.

\begin{theorem}\label{thm:narrow}
Assume Theorem 1.2 and the rank estimates of Sections 4.1--4.2 of
\cite{Shao}. Fix $c,\delta,\epsilon>0$, set $L=\log X$ and
$H=L^{6+\epsilon}$. Let $\mathcal B\subset (X,2X]\cap\mathbb Z$ have
$|\mathcal B|\ge\delta X/L^2$ and
$P^-(q(q+2))>X^c$ for every $q\in\mathcal B$. Then
\begin{equation}\label{eq:shortcount}
 \#\{(p,h):1\le h\le H,\ p-h,p,p+h\in\mathcal B\}
         \gg_{c,\delta,\epsilon} XH/L^6.
\end{equation}
For each fixed $\rho>0$, all but at most $\rho X/L^2$ members $p$ of
$\mathcal B$ have at least $c_\rho H/L^4$ such radii, where $c_\rho>0$
may also depend on $c,\delta,\epsilon$. All assertions are for
sufficiently large $X$.
\end{theorem}

\paragraph{Applications.}
Take $\mathcal B$ to be the Chen primes in $(X,2X]$, using
the dyadic lower bound in \cite[Theorem 6.1 and footnote 3]{GT}, which permits any fixed $0<c<3/11$. For each window retain the corresponding relative counting hypothesis of its theorem. This gives three primes $p-h,p,p+h$ and three
neighbours $p-h+2,p+2,p+h+2$, each of the latter prime or the product
of two large primes. In particular $2p=(p-h)+(p+h)$ and $6\mid h$.
This gives $\gg X/L^2$ centres. Taking the set of twin lower endpoints instead
requires a lower bound $\gg X/L^2$ for twins. With that input one would
obtain six actual primes. No such input is proved here.

\section{The relative counting argument}
Fix an integer $m\ge3$ with $24/m<\epsilon$. We use the following two
facts from~\cite{Shao}, with progression length three. In its Definition
3.1 each test uses a subfamily of one of $\mathcal L_{m,i},\Psi_i$ or
$\mathcal C$, of size at most $6m$. They are distinct integer linear
forms in a fixed number of displacement variables. Some tests omit a
fixed union of proper hyperplanes. If a possible equality pattern of
$t$ forms has $s<t$ distinct values and its equations have rank $r$
over $\mathbb Q$, the bounds of Sections 4.1--4.2 there give
\begin{equation}\label{eq:rank}
                      t-s\le 3(1+4/m)r
\end{equation}
whenever the solution subspace is not contained in the omitted set.
To pass to a subfamily, let $V$ be the solution space of its realized collision pattern. Partition the full family according to equality of restrictions to $V$. Every new equality holds identically on $V$, so the rank stays $r$. Distinct blocks of the original pattern remain distinct on $V$ by realizability. Away from the finitely many proper equality hyperplanes in $V$ and the omitted set the full pattern is realized. Adding forms cannot decrease the number of forms minus the number of blocks. Thus the full-family bound implies \eqref{eq:rank} for the subfamily.
Theorem 1.2 there says that on a prime cyclic group of order $N$,
$0\le f\le\nu$ with $\EE f\ge\delta_0>0$ gives
\begin{equation}\label{eq:shaocount}
 \EE_{n\bmod N,\ 1\le d\le D} f(n)f(n+d)f(n+2d)\gg_{\delta_0}1
\end{equation}
if $\eta^{-2}\le D\le N$ and the tests of Definition 3.1 hold for
$\nu$ with accuracy $\eta$ at scale $\eta D$, for sufficiently small
fixed $\eta$ depending on $m,\delta_0$.

Let $w$ be sufficiently large and fixed, $W=\prod_{\ell\le w}\ell$.
Use any $1\le b\le W$ with $(b(b+2),W)=1$. Choose a prime
$8X/W\le N\le16X/W$, $D=\lfloor H/W\rfloor$, $R=N^\kappa$, with
$0<\kappa<\min(c/2,1/(100m))$. Let $\chi$ be a real smooth function
supported in $[-1,1]$, with $\chi(0)>0$ and
$\int_0^\infty\chi'(x)^2dx=1$. For representatives $n=1,\ldots,N$ put
\[
 A=(\varphi(W)/W)\log R,\quad
 g(v)=\sum_{r\mid v}\mu(r)\chi(\log r/\log R),\quad
 \nu(n)= A^2 g(Wn+b)^2 g(Wn+b+2)^2.
\]
There are $W\prod_{\ell\le w}(1-\min(2,\ell-1)/\ell)
\asymp W(\varphi(W)/W)^2$ admissible classes with absolute constants.
Choose one containing at least the average number of members of
$\mathcal B$. Take $f(n)=A^2\chi(0)^4\ind_{Wn+b\in\mathcal B}$.
Then $f\le\nu$ since $R<X^c$, and $\EE f\gg\delta\kappa^2$ independently
of $w$. Thus $\delta_0$ can be fixed before $\eta$, and $\eta$ before
$w$. All these choices precede $X\to\infty$.

\paragraph{Divisor correlations with two entries per position.}
For a test with fixed displacement vector $x$ write $u_j=\psi_j(x)$,
$1\le j\le t$, $t\le6m$. There are $s$ distinct values. The $2s$
different integers $a=Wu_j+b+e$ with $e=0,2$ are pairwise distinct
after duplicates are removed since $W>2$. Put $\Delta$ equal to the
product of the differences over all unordered pairs of these distinct
integers (empty product one), and let
\[
 B_\Delta=\sum_{\ell>w,\ \ell\mid\Delta}1/\ell.
\]
Uniformly for $|u_j|\ll_m D$, the following estimates suffice, with
constants in the exponential depending only on $m,\chi$:
\begin{align}
 \EE_{n\bmod N}\prod_{j=1}^t\nu(n+u_j)
 &\ll_{m,w,\chi}(\log R)^{2(t-s)}\exp(C_m B_\Delta)+o(1),
                 \label{eq:repeat}\\
 \EE_{n\bmod N}\prod_{j=1}^t\nu(n+u_j)
 &=1+O_m\big(\exp(C_m(1/w+B_\Delta))-1\big)+o_w(1)
                      \quad(s=t).\label{eq:distinct}
\end{align}
Here and below $\chi$ is fixed once for all. Unwrapping the cyclic
shifts only changes $O_m(D)$ boundary terms. They cost $o(1)$ after
averaging, since divisor counts of nonzero arguments are $N^{o(1)}$,
and no argument is zero by admissibility. Extend $g$ to negative
arguments using positive divisors of the absolute value.

Expand the $4t$ divisor sums. A simultaneous set of divisibilities
imposes either one residue class modulo the least common multiple, or
an inconsistent system. Replacing the integer average by its residue
density costs $O_m(A^{2t}R^{4t}/N)=o(1)$. Group divisor slots by the
$2s$ distinct shifts $a$, calling the slot sets $J_a$. Fourier inversion
in the form
\[
 \chi(y)=\int_{\mathbb R}\widehat g_0(\xi)e^{-(1+i\xi)y}\,d\xi
\]
uses a rapidly decreasing transform of $e^y\chi(y)$, with normalization
absorbed in $\widehat g_0$. Write $z_j=(1+i\xi_j)/\log R$ for each
slot, $z_E=\sum_{j\in E}z_j$. After inversion we may sum over all
squarefree divisors, as inversion gives zero above $R$. Absolute
convergence follows from the bound $\prod_\ell(1+C_m\ell^{-1-1/\log R})
\ll_m(\log R)^{O_m(1)}$ for the sum of absolute local contributions.
Hence $\max |\xi_j|>\sqrt{\log R}$ gives negligible error, even after
normalization. Here the slot indices are local to this calculation.

At $\ell\le w$ the Euler factor equals one. At $\ell>w$ not dividing
$\Delta$ it is
\[
      1+\sum_a\sum_{\varnothing\ne E\subseteq J_a}
                         (-1)^{|E|}\ell^{-1-z_E}.
\]
Indeed simultaneous divisibility at two different shifts is impossible.
At primes dividing $\Delta$ the change is $O_m(1/\ell)$. Comparing to
\[
   \prod_a\prod_{\varnothing\ne E\subseteq J_a}
                   (1-\ell^{-1-z_E})^{-(-1)^{|E|}}
\]
therefore costs a multiplicative error differing from one by at most
$\exp(C_m(1/w+B_\Delta))-1$ over all primes above $w$. These comparison
factors are bounded away from zero locally for large $w$. The completed
product for one group is $\prod_{E\ne\varnothing}\zeta(1+z_E)^{(-1)^{|E|}}$.
Removing the primes through $w$ gives a factor $(1+o_w(1))W/\varphi(W)$
per group since $\sum_{E\ne\varnothing}(-1)^{|E|}=-1$. By the pole
of $\zeta$ each completed group contributes $(\log R)^{-1}$ times
\[
 \prod_{\varnothing\ne E\subseteq J_a}
         \left(\sum_{j\in E}(1+i\xi_j)\right)^{-(-1)^{|E|}}
\]
up to uniform relative error $O_m((\log R)^{-1/2})$ on the truncated
box. This rational function grows at most polynomially, so its integral
against the absolute transforms is bounded. Counting $2s$ groups proves
\eqref{eq:repeat}. For $s=t$ each group has two slots, and its integral
is exactly one. Indeed the rational factor is
$(1+i\xi)(1+i\xi')/(2+i\xi+i\xi')$. Write the reciprocal denominator
as the integral of $e^{-(2+i\xi+i\xi')y}$ over $y\ge0$ and differentiate
the inversion formula to get $\int_0^\infty\chi'(y)^2dy$. This proves
\eqref{eq:distinct} with the stated error (the absolute transform bound
also controls multiplication by the local errors).

\paragraph{Checking the tests and completing the proof.}
The displacement box has sides between $\eta D$ and $4D$ and coordinates
in $[-2D,2D]$, up to rounding. The excluded hyperplanes and all
nontrivial pairwise equalities occupy $O_{m,\eta}(1/D)$ of it. On the
remaining tuples $|\Delta|\ll_{m,w}D^{O_m(1)}$. At any prime $\ell>w$
the zero set of this product of differences occupies $O_m(1/\ell)$ of
the residue box, since the nonconstant differences have a nonzero
coefficient modulo $\ell$ for $w$ sufficiently large, and a constant
difference is $\pm2$. Take the product of
the primes through $c_1\log D$ with $c_1$ small. The box distribution
is bounded by a constant times uniform modulo that product. Expand the nonnegative
product of $1+(e^{C_m/\ell}-1)\ind_{\ell\mid\Delta}$ over these primes
above $w$ and subtract the constant term. Its uniform mean is
$\prod_{w<\ell\le c_1\log D}(1+O_m(\ell^{-2}))-1=O_m(1/w)$ by the
Chinese remainder theorem. The
remaining prime divisors contribute $O_{m,w}(1/\log\log D)$ to
$B_\Delta$. Thus the average error of \eqref{eq:distinct} is
$O_m(1/w)+o_{m,w,\eta}(1)$. In particular the pointwise upper bound
alone is not used to approximate the average by one.

For a collision pattern of rank $r$ the fraction of the box is
$O_{m,\eta}(D^{-r})$ by solving for pivot variables. In
\eqref{eq:repeat}, the nonzero difference product is still polynomial
in $D$, so $\exp(C_m B_\Delta)\le (\log D)^{O_m(1)}$ by Mertens.
Its total contribution is at most
\[
 O_{m,w,\eta}\left(D^{-r}L^{2(t-s)+o(1)}\right)=o(1),
\]
by \eqref{eq:rank} and $24/m<\epsilon$. There are finitely many
patterns. Taking $w$ sufficiently large and then $X$ large verifies
all the tests, including the restricted ones, with error at most $\eta$.
The empty test with a restriction has just the hyperplane error.
Applying \eqref{eq:shaocount} gives $\gg ND/L^6\gg_w XH/L^6$ triples.
The support is contained in the first half of $[1,N]$ and $2D=o(N)$,
so there is no wrap. Their integer step is $h=Wd$. This proves
\eqref{eq:shortcount}. If more than $\rho X/L^2$ centres had fewer
than $c_\rho H/L^4$ radii, take $\lfloor\rho X/L^2\rfloor$ of them as
a new set and use \eqref{eq:shortcount} with $\delta=\rho/2$. Choosing
$c_\rho$ sufficiently small gives a contradiction. \hfill$\square$

\section{The eight-power bound under the earlier relative theorem}
\paragraph{Proof of Theorem~\ref{thm:published}.}
\begin{proof}
For this proof take $m=3$ solely to bound the number of divisor slots
and fix $0<\kappa<\min(c/2,1/300)$. We read the displacement sum in
Definition 2.1(3) of the arXiv version of \cite{ShaoOld} as a normalized
average, as in Proposition 2.6 and Lemma 9.2 there. The empty subfamily
forces this normalization. Explicitly we divide the sum over displacement vectors by the number of such vectors. In the three test families the respective bounds for the number of forms and the collision loss per unit rank are $(12,4)$, $(8,4)$ and $(5,2)$, including the separate case after Proposition 2.5.
Suppose there is no common lower constant for all sufficiently large fixed $C$, allowing the threshold in $X$ to depend on $C$. For each $j$ choose a fixed $C_j\ge j$ with arbitrarily large counterexamples to the lower bound $j^{-1}XH/L^6$ at $H=C_jL^8$. Choose such $X=X_j$ increasing with $\log L\ge C_j$. Use the same construction with $w\to\infty$ so slowly
that $W\le j^{1/4}$. Put $D=\lfloor C_jL^8/W\rfloor$ and $S=\lceil j^{1/4}L^8\rceil=o(D)$.
For $k=3$, Definition 2.1, Proposition 2.5 and the following remark
of \cite{ShaoOld} use at most twelve forms and have $t-s\le4r$
for a collision of rank $r$. We verify the required averages over
convex bodies $\Omega$ of inradius $U\ge S$ contained in
$[-U^B,U^B]^a$ with any fixed $B\ge1$, in fixed dimension $a$.

Here are details to cover large bodies and cyclic reduction. At a given
vector $x$ partition $[1,N]$ into at most $t+1$ intervals on which
all $n+\psi_i(x)$ reduce to $n+v_i$ with $|v_i|\le N$ and $v_i$
constant on the interval. The previous divisor calculation applies
on each interval, with the main term multiplied by its length divided
by $N$ and the same absolute error $O(A^{2t}R^{4t}/N)$. The number
$s$ of distinct values is now counted modulo $N$. All estimates in
the calculation are uniform as $w$ grows this slowly. In particular,
the small-prime removal errors in the zeta factors are
$O_m(\log(2w)/\sqrt{\log R})$, by summing $(\log\ell)/\ell$. The
normalized group factors in the repeated case have overall prefactor
$A^{2(t-s)}\le L^{2(t-s)}$. Thus there is no growing constant from $W$.

We use the following elementary counting observation. In a convex
body of inradius $U$, the number of points of a given residue vector
modulo $d\le U$ is $O_a(\operatorname{vol}(\Omega)/d^a)$, by enclosing
points in disjoint cubes of side $d$ and dilating the body about an
inball centre by $1+O_a(d/U)$. The inner dilation similarly gives
$\#(\Omega\cap\mathbb Z^a)\asymp_a\operatorname{vol}(\Omega)$ for
large $U$. An affine system of rank $r$ holds on $O_a(U^{-r})$ of
the lattice points by covering with cubes of side comparable to $U$
and solving for pivot variables.

First suppose $U^B\le N^{1/2}$. Then collisions are ordinary equalities.
Each reduced difference is of the form
$W(\psi_i-\psi_j+eN)+a'$ with $e=0,\pm1$, $a'=0,\pm2$.
For tuples without collisions use the union of these possible factors,
omitting identically zero ones. Constant factors from the same position
are just $\pm2$. For $e\ne0$ the factor can be large, so we give an
averaging bound also valid for larger bodies. In this small-body case
one may instead omit the $O_m(U^B)$ boundary terms of the $n$-average
at cost $N^{-1/2+o(1)}$ and take $e=0$ only. The difference product
then has size at most $U^{O_{m,B}(1)}$. Truncation at $c_1\log U$
as above gives mean local error $O_m(1/w)+o(1)$ on distinct tuples.
For a collision pattern of rank $r$ one needs the bounded mean of the
correction even on its subspace. Parametrize by the nonpivot integer
coordinates, solving the fixed rational equations. In each covering
cube of side $\asymp U$ these free coordinates range in a box of side
$O(U)$ which can be enlarged to side $\asymp U$. After clearing fixed
denominators each difference of distinct positions is nonzero as a
polynomial on the subspace for a realized exact pattern. A constant
nonzero difference comes from $\pm2$ up to fixed denominators. The
same residue-box argument bounds the average of the exponential
correction by $O_m(1)$ on the free box, counting only valid points
and extending by zero. Summing the covering cubes therefore gives
$O_m(U^{-r} L^{2(t-s)})=o(1)$, since $U/L^8\to\infty$. This also
covers a zero-dimensional subspace by direct evaluation.

If $U^B>N^{1/2}$, partition the ambient lattice into cubes of side
$V=\lfloor N^{1/(4B)}\rfloor$. Those meeting $\Omega$ have combined
volume $O_a(\operatorname{vol}(\Omega))$ by the same dilation argument.
In each cube the fraction with a collision modulo $N$ is $O_m(1/V)$
by varying a coordinate with nonzero coefficient. This absorbs any
fixed power of $L$ in \eqref{eq:repeat}, including the correction since
the actual shifts are $O(N)$ apart. On each cube and for each pair of
different forms there are only $O_m(1)$ possible multiples of $N$ to
subtract from their difference to give a shift difference of size at
most $2N$. Each resulting affine polynomial has size $O_m(WN)$ on
the cube. Include all these possibilities in a product, with $a'$ as
above. Discarding zeros of this enlarged product costs $O_m(1/V)$ of
the cube with a polylogarithmic bound for the actual correlation.
For the remainder the product is at most $V^{O_{m,B}(1)}$, and each
nonconstant affine factor has a coefficient nonzero modulo every
prime above $w$. The residue-box argument through $c_1\log V$ bounds
the mean absolute local error by $O_m(1/w)+o(1)$. This proves the
three families of tests in Definition 2.1 of \cite{ShaoOld}.

Theorem 1.4 of \cite{ShaoOld} now yields $\gg ND/L^6\gg XH/(W^2L^6)$
triples. Here $S/D\ll j^{-1/2}$ and $W^2\le j^{1/2}$, so the resulting factor $\gg j^{-1/2}$ contradicts the assumed loss $j^{-1}$. This proves the asserted uniform lower constant. Reapply the total-count argument to a set of deficient
centres as before. One can use the larger of the two resulting window
constants, adjusting the lower bounds by a fixed ratio.
\end{proof}

\paragraph{Order of magnitude and the small-radius tail.}
For either window and any $1\le U\le H$, the number of triples with
$h\le U$ is $O_c(XU/L^6)$. Indeed $6\mid h$, so the six shifts
$-h,-h+2,0,2,h,h+2$ are distinct. For a fixed step let $\Delta(h)$ be the product of their pairwise
differences. The upper-bound sieve for sifted sets \cite{IK} gives
\[
 \ll_c X L^{-6}\prod_{\ell\mid\Delta(h)}(1+C/\ell)
\]
choices of $p$, with the product over primes. Indeed, at primes
through $Z=X^{\min(c/2,1/1000)}$ let $b_\ell$ be the number of forbidden
classes. Assume there is no local obstruction. The large sieve gives
$O(X+Q^2)$ divided by the sum over squarefree $d\le Q=X^{1/4}$
supported on those primes of $\prod_{\ell\mid d} b_\ell/(\ell-b_\ell)$.
Under the full product measure proportional to these weights the mean
of $\log d$ is at most $6\log Z+O(1)$, so at least half the mass is
retained. Mertens' formula gives the claimed bound since $b_\ell=6$
away from the divisors of $\Delta(h)$. The difference product is a
fixed polynomial of size $O((1+U)^{15})$. On expanding the correction,
each odd prime has at most $15$
exceptional classes. For squarefree $d\le U$ the fraction of steps with $d\mid\Delta(h)$
is $O(15^{\omega(d)}/d)$ by the Chinese remainder theorem, where
$\omega$ counts distinct prime factors. These divisors have bounded
total mean since $\sum_{d\ge1}(15C)^{\omega(d)}/d^2<\infty$,
and larger divisors contribute at most
$U^{-1}(1+C)^{\omega(|\Delta(h)|)}=U^{-1+o(1)}$ for each valid step
as $U$ grows.
Consequently a fixed positive fraction of the count in
\eqref{eq:shortcount} can be required to have $h\ge c' H$ for some
small fixed $c'>0$. These are sufficient windows. No necessity claim
for exponents six or eight follows from this argument.

\paragraph{Residue restrictions and the remaining gap.}
If the entries exceed $5$ and all six numbers avoid $2,3,5$, then
\[
 h\equiv0,12,18\pmod{30},\qquad
 30\nmid h\ \Longrightarrow\ p\equiv4\pmod5.
\]
Indeed $6\mid h$ and the six shifts modulo $5$ cover every residue if
$h\equiv\pm1$. If $h\equiv\pm2$, only $p\equiv4$ works. The triple
$5,11,17$ with step $6$ has all three neighbours prime because its
first entry is $5$ itself. A larger example has centre $1322159$ and
step $12$, with twin lower endpoints $1322147,1322159,1322171$.
For comparison, at $X=15000$ the three primes $18839,18869,18899$ have common difference 30. Their right neighbours are $83\cdot227$, $113\cdot167$ and $41\cdot461$. Each factor exceeds the corresponding base raised to $3/11$. Thus a Chen progression can have three composite neighbours.
The bound $O_c(XU/L^6)$ shows that covering $\gg X/L^2$ centres
requires $U\gg L^4$. This leaves a gap to both sufficient windows.
Even arbitrarily many progressions in a Chen set are consistent with
all their shifted neighbours beyond a threshold being semiprime.
\paragraph{A test that singles out spacing two.}
Write $\mathcal B$ for the Chen set above, $R(p)$ for the number of
its allowed positive radii through $H$, and
$\lambda_{\rm L}(n)=(-1)^{\Omega(n)}$, where $\Omega$ counts prime
factors with multiplicity. For $p\in\mathcal B$ the exact identity is
\begin{equation}\label{eq:parity}
 \sum_{p\in\mathcal B}R(p)(1-\lambda_{\rm L}(p+2))
       =2\sum_{\substack{p\in\mathcal B\\p+2\ {\rm prime}}}R(p).
\end{equation}
The left side is nonnegative. Strict positivity at arbitrarily large
scales suffices for infinitely many twins. For the window of
Theorem~\ref{thm:narrow}, subject to its stated inputs, a lower bound
$\gg XH/L^6$ on this side is equivalent to $\gg X/L^2$ twins with
lower endpoint in $(X,2X]$. The reverse implication applies the theorem
to the twin subset. For the forward implication one uses
\[
                 \sum_{p\in\mathcal B}R(p)^2\ll XH^2/L^{10}.
\]
Indeed the diagonal is $O(XH/L^6)$ by the six-shift bound. Two distinct
positive radii $h,k$ are multiples of six. The five positions
$0,\pm h,\pm k$ and their translates by two give ten distinct shifts.
The same large sieve with ten shifts gives $O(X/L^{10})$ times the
local correction product. Its mean is bounded. The difference product
is $O((1+H)^{45})$, and each odd prime has at most $45\ell$ zeros
among pairs modulo $\ell$, by the line count. For squarefree $d\le H$
the exceptional fraction is $O(45^{\omega(d)}/d)$ by the Chinese
remainder theorem. Larger divisors cost $H^{-1+o(1)}$ per valid pair
as above. This proves the second moment bound, and Cauchy--Schwarz
applied to the right of \eqref{eq:parity} proves the implication.
The same comparison holds for $C L^8$ if the sufficient constant $C$
is chosen to accommodate a specified twin density in the reverse
implication. Equation~\eqref{eq:parity} is a reduction only. None of
the unsigned counts bounds its left side away from zero.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.

\end{document}